\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\Ear}{E_{\mathrm{ar}}}
\newcommand{\Ean}{E_{\mathrm{an}}}
\newcommand{\wbar}{\bar w_H}
\newcommand{\rbar}{\bar r}
\makeatletter
\g@addto@macro\UrlBreaks{\do\_}
\makeatother
\DeclareUrlCommand\lean{\urlstyle{tt}}
\newcommand{\leanurl}{\url{https://github.com/telaviv/log-ridout-theorem}}
\newcommand{\leancommit}{\texttt{72f4253}}

\hypersetup{pdftitle={Ridout's theorem for logarithms of rational numbers: the denominator form},pdfauthor={Shawn Krisman}}

\begin{document}

\title[Ridout's theorem for logarithms]{Ridout's theorem for logarithms of rational numbers: the denominator form}

\author{Shawn Krisman}


\begin{abstract}
Let $x=u\log s+v$, where $s\ne1$ is a positive rational number and $u\ne0$, $v$ are rational; this includes every
nonzero rational linear combination of logarithms of positive rational numbers. For a finite set $D$ of primes let
$s_D(q)$ be the largest divisor of $q$ composed of primes in $D$. We prove that for every $\varepsilon>0$ the
inequality $|x-p/q|>s_D(q)\,q^{-2-\varepsilon}$ holds for all integers $p$ and all sufficiently large integers $q$.
This is the denominator half of Ridout's theorem for $x$; it contains the bound $\mu(x)=2$ of Liu, Jiang and Zhang
and our earlier bound for denominators composed of primes in $D$. Consequences: along the continued-fraction
convergents $p_k/q_k$ of $x$, $\log s_D(q_k)/\log q_k\to0$; in every integer base, the first repeated factor and
the subword complexity of the digits of $x$ satisfy $\limsup p_b(k)/k\ge\limsup r_b(k)/k\ge2$, any fifteen
consecutive digit blocks of equal length near the start take at least three values, and, by a recent theorem of Yu,
$\liminf p_b(k)/k\ge3$. The proof combines Yu's valuation-profile argument for $\pi$ with moving-centre
interpolation and a twisted row decomposition. We also show that Yu's mechanism for the numerator half cannot work
for logarithms: at $p=0$ the cleared interpolation matrix keeps full rank. The numerator half remains open. The theorem and the corollaries, except the
bound $\liminf p_b(k)/k\ge3$, are formally verified in Lean~4 with Mathlib.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

In this paper $\log$ is the natural logarithm and $\NN=\{0,1,2,\dots\}$. For a finite set $D$ of primes and an integer
$n\ge1$, the \emph{$D$-part} of $n$ is
\[
s_D(n)=\prod_{\ell\in D}\ell^{v_\ell(n)},\qquad s_\varnothing(n)=1,
\]
the largest divisor of $n$ all of whose prime factors lie in $D$. Ridout \cite{Rid57,Rid58} proved that for an
algebraic irrational number $\alpha$, finite sets $P,D$ of primes and $\varepsilon>0$,
\[
\Bigl|\alpha-\frac pq\Bigr|>\frac{s_P(|p|)\,s_D(q)}{q^{2+\varepsilon}}
\]
for all large $q$ and all $p\ne0$. Yu \cite{YuR} recently proved the same inequality for $\alpha=\pi$, building on
the theorem $\mu(\pi)=2$ of OpenAI \cite{OAI} and on his base-$b$ result $\mu_b(\pi)=1$ \cite{Yu}. We prove the
denominator half for logarithms of rational numbers, and we explain why the numerator half is out of reach of the
same method.

\begin{theorem}\label{thm:R}
Let $x=u\log s+v$ with $s\in\QQ_{>0}\setminus\{1\}$, $u\in\QQ\setminus\{0\}$ and $v\in\QQ$. Let $D$ be a finite set of
primes and $\varepsilon>0$. Then there is $Q=Q(x,D,\varepsilon)$ such that
\begin{equation}\label{eq:R}
\Bigl|x-\frac pq\Bigr|>\frac{s_D(q)}{q^{2+\varepsilon}}
\end{equation}
for every integer $q\ge Q$ and every $p\in\ZZ$. The fraction $p/q$ need not be reduced.
\end{theorem}

Every real number $\sum_kc_k\log s_k$ (a finite sum) with $c_k\in\QQ$, $s_k\in\QQ_{>0}$ and $\sum_kc_k\log s_k\ne0$ equals
$u\log s$ with $s\in\QQ_{>0}\setminus\{1\}$ and $u\in\QQ\setminus\{0\}$ \cite[Cor.~12]{LJZ}, so Theorem~\ref{thm:R} applies to
$\sum_kc_k\log s_k+v$ for every $v\in\QQ$. For $D=\varnothing$, Theorem~\ref{thm:R} is the theorem $\mu(x)=2$ of Liu,
Jiang and Zhang \cite{LJZ}. For $D$-smooth $q$, that is, $s_D(q)=q$, it is the bound $|x-p/q|>q^{-1-\varepsilon}$
of our earlier paper \cite{Kri}, which gives the base-$b$ exponent $\mu_b(x)=1$. Theorem~\ref{thm:R} interpolates between
the two: if $s_D(q)\ge q^\lambda$ then $|x-p/q|>q^{-2+\lambda-\varepsilon}$. For example, for $q=2^nq'$ with $q'$ odd and
$2^n\ge q'$ we get $|x-p/q|>q^{-3/2-\varepsilon}$.

\begin{corollary}\label{cor:conv}
Let $x$ be as in Theorem~\ref{thm:R}, let $D$ be a finite set of primes, and let $p_k/q_k$ be rational numbers with
$q_k\to\infty$ and $|x-p_k/q_k|\le q_k^{-2}$; for instance the continued-fraction convergents of $x$. Then
$\log s_D(q_k)/\log q_k\to0$.
\end{corollary}

For the digits, fix $b\ge2$ and write the fractional part of $x$ as $x-\lfloor x\rfloor=\sum_{k\ge0}d_kb^{-k-1}$ with
$d_k\in\{0,\dots,b-1\}$, indexing the first digit by $0$. For $i,L\ge0$ let $d[i,i+L)=d_i\cdots d_{i+L-1}$. Let $r_b(k)$
be the least $r$ such that $d[r,r+k)=d[i,i+k)$ for some $i<r$ (the first repeated factor), and let $p_b(k)$ be the
number of distinct factors of length $k$ (the subword complexity). These are the statistics studied by Bugeaud and
Kim \cite{BK17} and by Bugeaud, Kaneko and Kim \cite{BKK25}.

\begin{corollary}\label{cor:digits}
Let $x$ be as in Theorem~\ref{thm:R} and let $b\ge2$ be an integer.
\begin{enumerate}
\item[(a)] For every $\eta>0$ and all large $q$: if $b^k\mid q$ then $|x-p/q|>b^kq^{-2-\eta}$ for every $p\in\ZZ$.
\item[(b)] $\limsup_kp_b(k)/k\ge\limsup_kr_b(k)/k\ge2$.
\item[(c)] For every $C>0$, all large $t$ and every integer $0\le i\le Ct$, the fifteen consecutive blocks
$d[i+jt,i+(j+1)t)$, $0\le j<15$, take at least three distinct values.
\item[(d)] Let $k\ge2$, and let $\mathcal V$ be the set of sequences $(w_n)_{n\ge0}$ over $\{0,\dots,b-1\}$ whose aligned
blocks $w[jk^i,(j+1)k^i)$, $j\ge0$, take at most two values at every scale $k^i$; this includes the codings of
fixed points of binary $k$-uniform substitutions. Then $\inf_{w\in\mathcal V}\#\{n<N:w_n\ne d_n\}/\log N\to\infty$.
\item[(e)] $\liminf_kp_b(k)/k\ge3$. Moreover, the conclusions of \cite[Thm.~1.3(3)]{Yu03} hold for the digits of $x$.
\end{enumerate}
\end{corollary}

Part (a) is Theorem~\ref{thm:R} with $D$ the set of primes dividing $b$. Parts (b)--(d) follow from (a) by Yu's
arguments for $\pi$ \cite[\S5]{YuR}, and part (e) follows from (a) by a theorem of Yu on separated words
\cite[Thm.~1.1]{Yu03}, whose hypothesis \cite[(1.2)]{Yu03} is (a) for an irrational number. For comparison, $\mu(x)=2$ alone gives only
$\limsup_kp_b(k)/k\ge4/3$ \cite{BKK25}, and the number $\sum_{m\ge1}2^{-2^m}$ has irrationality exponent $2$ but
$\limsup_kr_2(k)/k=3/2$ \cite{BK17}. So Corollary~\ref{cor:digits}(b) is not a consequence of the bound $\mu(x)=2$ alone.
None of the results is effective.

\subsection*{The numerator half}
Ridout's theorem also saves the $P$-part of the numerator. For $\pi$, Yu \cite{YuR} obtains this from a second
row decomposition of the same interpolation matrix, whose vectors do not depend on the interpolation index $j$; the
reason is $e^{2\pi ij}=1$. For $\log r$ the multiplicative coordinate of the $j$-th centre is $r^j$, which moves
with $j$. In Section~\ref{sec:numerator} we show that this is a genuine obstruction: when the numerators are
replaced by $0$, the cleared matrix still has full rank, by the moving-centre interpolation theorem itself
(Proposition~\ref{prop:p0}). Consequently no row decomposition of Yu's type (one valid on all columns, polynomial in the
numerators) gives any numerator gain (Proposition~\ref{prop:formal}). The numerator half for $\log r$ is equivalent to the denominator half for
$1/\log r$, and we leave it open.

\subsection*{Context}
In 2026 OpenAI \cite{OAI} proved $\mu(\pi)=2$ by a separated-weight interpolation theorem combined with Laurent's
interpolation determinants \cite{Lau91}. Liu, Jiang and Zhang \cite{LJZ} extended the interpolation theorem to
moving centres and proved $\mu(\log r)=2$ for every positive rational $r\ne1$. Yu showed that for denominators $b^n$ the
arithmetic side of the determinant gains a large power of $b$ \cite{Yu}, and then, by following the valuation
profile of each prime separately, proved Ridout's theorem for $\pi$ \cite{YuR}. In \cite{Kri} we transferred Yu's
base-$b$ argument to $\log r$. Chudnovsky \cite{Chu30820} proved the analogue of $\mu=2$ for linear forms in several
logarithms of rational numbers. Combined with $\mu(\log r)=2$, a theorem of Adamczewski \cite{Ada10}, generalising
Ferenczi and Mauduit \cite{FM97}, already gives a lower bound for the subword complexity of the base-$b$ expansion
of $\log r$; Corollary~\ref{cor:digits}(b) and (e) are linear lower bounds with the constants $2$ and $3$.

The references \cite{OAI,LJZ,Yu,YuR,Yu03,Chu30820,Kri} are recent preprints that have not been peer-reviewed;
\cite{OAI,LJZ,Yu,YuR,Yu03,Chu30820,Kri} state that their proofs were produced with substantial help from AI systems. The proofs of
\cite{OAI,Yu,YuR,Yu03,Chu30820,Kri} come with Lean formalisations; \cite{LJZ} states that its proof was checked in Lean but
links no code, and an independent Lean proof of $\mu(\log r)=2$ is \cite{RLog}, an AI-generated repository that, according
to its documentation, has not been reviewed by human experts. We say below exactly what we use from these sources and how it
is checked.

\subsection*{The method and what is new}
Assume that \eqref{eq:R} fails for $x=\log r$ along a sequence of fractions. Following Yu \cite{YuR}, we pass to a
subsequence along which, for every $\ell\in D$, the normalised valuation $v_\ell(q)\log\ell/\lceil\log q\rceil$
converges to some $t_\ell\ge0$. Put $\tau=\sum_\ell t_\ell\le1$. The bad fractions then satisfy $|\log r-p/q|\le
q^{-\nu}$ with $\nu=2+\varepsilon/2-\tau$. We feed $m$ of them into the moving-centre interpolation matrix of Liu,
Jiang and Zhang, as in \cite{Kri}. The analytic upper bound for its determinant holds for every $\nu>0$. On the
arithmetic side, each $\ell\in D$ contributes a separate row decomposition with coefficients divisible by powers of
$\ell$ (Lemma~\ref{lem:rowdec}), and the coprimality of distinct primes multiplies the savings. The gain
$A(1-\eta)\tau$ from the denominators exactly cancels the loss of $\tau$ in the approximation exponent.

The new point is that Yu's denominator decomposition survives the twist $r_1^{jh}r_2^{(K-1-j)h}$ coming from the
moving centres $r^j$: Yu's denominator labels already carry the interpolation index, so the twist can be placed in the
integer vectors, exactly as in \cite{Kri}. The cost of the twist, $(K-1)\log r_2/w_0$ per unit of $MH$, is the term of
\cite[(18)]{LJZ} and tends to $0$ in Yu's parameters. The rest of the argument is Yu's \cite[\S\S2--4]{YuR}, with the
base-$b$ parameter lemma of \cite{Kri} at the exponent $1+\varepsilon/2$.

\subsection*{Status of the proof}
The text below is a complete proof of Theorem~\ref{thm:R} except for the interpolation theorem
(Theorem~\ref{thm:interp}), which we quote from \cite{LJZ}, and three results that we quote from \cite{Kri}: the truncation
lemma (Lemma~\ref{lem:trunc}), the analytic upper bound (Proposition~\ref{prop:analytic}) and the parameter lemma. Their
proofs in \cite{Kri} use the approximations only through the properties stated after each citation, so they apply here
verbatim. Theorem~\ref{thm:interp} is proved in Lean, with the standard axioms only, in the library \cite{RLog}; that
formal proof is kernel-checked but has not been read by a human expert. Corollary~\ref{cor:digits}(b)--(d) use the combinatorial arguments of
\cite[\S5]{YuR}, which we have checked, and (e) uses \cite{Yu03}, whose combinatorics we have not checked. The formal
verification is described in Section~\ref{sec:lean}.

We searched for earlier proofs of these statements on arXiv, on the Hexagon preprint server (hexagonmath.org), on
GitHub and on Zenodo on 5~December~2026, and found none; we did not search MathSciNet.

\subsection*{Organisation}
Section~\ref{sec:setup} recalls the interpolation theorem, extracts the valuation profile and sets up the matrix.
Section~\ref{sec:arith} proves the arithmetic lower bound, and Section~\ref{sec:proof} the analytic bound, the choice
of parameters and Theorem~\ref{thm:R}. Section~\ref{sec:cor} deduces the corollaries. Section~\ref{sec:numerator}
discusses the numerator half, Section~\ref{sec:remarks} contains exact checks, and Section~\ref{sec:lean} describes
the formal verification.
\section{Interpolation, valuation profiles and the matrix}\label{sec:setup}

We use multi-index notation: for $\alpha,\beta\in\NN^m$ and $w\in\RR^m$, $w\cdot\alpha=\sum_iw_i\alpha_i$,
$|\alpha|=\sum_i\alpha_i$, $\beta\le\alpha$ means $\beta_i\le\alpha_i$ for all $i$, $X^\alpha=\prod_iX_i^{\alpha_i}$,
$q^\alpha=\prod_iq_i^{\alpha_i}$ and $\binom\alpha\beta=\prod_i\binom{\alpha_i}{\beta_i}$. We use $0^0=1$.

\subsection{Moving-centre interpolation}
Let $m\ge1$. For positive rationals $W=(w_0,w_1,\dots,w_m)$ let $\cP_W(H)$ be the space of complex polynomials in
$Y,X_1,\dots,X_m$ spanned by the monomials $Y^hX^\alpha$ with $w_0h+w\cdot\alpha\le H$, where $w=(w_1,\dots,w_m)$.
For positive rationals $V=(v_0,v_1,\dots,v_m)$ let $\cJ_V(H)$ be the quotient of $\CC[[t,u_1,\dots,u_m]]$ by the
ideal of series all of whose monomials $t^su^\beta$ satisfy $v_0s+\sum_iv_i\beta_i\ge H$.

\begin{theorem}[Liu--Jiang--Zhang {\cite[Cor.~4]{LJZ}}]\label{thm:interp}
Let $m,K\ge1$ be integers and $w_0,v_0,\theta$ positive rationals with
\begin{equation}\label{eq:interp-hyp}
\theta<1,\qquad K\frac{w_0}{v_0}\theta^m<1.
\end{equation}
There are successive lower thresholds for positive rationals $w_1,\dots,w_m$, the $i$-th depending only on
$(m,K,w_0,v_0,\theta)$ and $w_1,\dots,w_{i-1}$, with the following property. Put $W=(w_0,w_1,\dots,w_m)$ and
$V=(v_0,w_1/\theta,\dots,w_m/\theta)$. There is an integer $R\ge1$, depending only on $m$, $K$, $W$ and $V$, such that for all
pairwise distinct $y_0,\dots,y_{K-1}\in\CC^\times$ and all $\zeta_{ji}\in\CC$ $(0\le j<K$, $1\le i\le m)$ the map
\begin{gather*}
\cP_W(H)\to\bigoplus_{j=0}^{K-1}\cJ_V(H),\\
P\mapsto\Bigl(P\bigl(y_j(1+t),\ \zeta_{j1}+u_1+\log(1+t),\ \dots,\ \zeta_{jm}+u_m+\log(1+t)\bigr)\Bigr)_{j<K}
\end{gather*}
is surjective for every $H=NR$ with $N\ge N_0$, where $N_0$ may depend on the $y_j$ and $\zeta_{ji}$.
\end{theorem}

This is the form used in \cite{Kri}; it is proved in Lean in \cite{RLog} (see Section~\ref{sec:lean}). The weight
thresholds do not depend on the centres, and no condition is imposed on the $\zeta_{ji}$; both facts are used below,
the second one in Section~\ref{sec:numerator}.

\subsection{Valuation profiles}
Fix $r=r_1/r_2$ with coprime positive integers $r_1,r_2$, $r\ne1$, and put $\xi=\log r$. Fix a finite set $D$ of primes
and $\varepsilon>0$, and assume that \eqref{eq:R} fails for $x=\xi$ for infinitely many pairs $(p,q)$:
\begin{equation}\label{eq:bad}
\Bigl|\xi-\frac pq\Bigr|\le\frac{s_D(q)}{q^{2+\varepsilon}},\qquad q\to\infty.
\end{equation}
We do not assume that $p/q$ is reduced. Put $w(q)=\lceil\log q\rceil$. Since $s_D(q)\le q$, the vector
$\bigl(v_\ell(q)\log\ell/w(q)\bigr)_{\ell\in D}$ has nonnegative coordinates with sum $\log s_D(q)/w(q)\le1$. Passing to a
subsequence, we may assume that each coordinate converges to a limit $t_\ell\ge0$. Put
\[
\tau=\sum_{\ell\in D}t_\ell\in[0,1],\qquad s_0=2+\frac\varepsilon2,\qquad\nu=s_0-\tau\ge1+\frac\varepsilon2.
\]
Along the subsequence $\log s_D(q)=(\tau+o(1))w(q)$ and $w(q)/\log q\to1$, so \eqref{eq:bad} gives
\begin{equation}\label{eq:nu}
\Bigl|\xi-\frac pq\Bigr|\le q^{-\nu}
\end{equation}
for all large $q$ in the subsequence. Moreover, for every $\delta>0$ a tail of the subsequence satisfies
\begin{equation}\label{eq:box}
l_\ell\,w(q)\le v_\ell(q)\log\ell\le u_\ell\,w(q)\quad(\ell\in D),\qquad l_\ell=\max(0,t_\ell-\delta),\quad u_\ell=t_\ell+\delta.
\end{equation}
We put $\tau_-=\sum_\ell l_\ell$ and $\tau_+=\sum_\ell u_\ell$, so that $\tau_+-\tau_-\le2|D|\delta$.

\subsection{Set-up}
Fix integers $m,K\ge1$ and positive rationals $w_0,v_0,\theta,F$ satisfying \eqref{eq:interp-hyp} and $F>2/\theta$, and a
box radius $\delta>0$; all are chosen in Section~\ref{sec:proof}. Choose $m$ pairs $(p_i,q_i)$ from the tail of the
subsequence, one after another, satisfying \eqref{eq:nu} and \eqref{eq:box}, and such that
\[
w_i=\lceil\log q_i\rceil
\]
exceeds the $i$-th threshold of Theorem~\ref{thm:interp}. This is possible because the thresholds do not depend on the
centres and the $q_i$ are unbounded. Put $w_*=\min_iw_i$ and, for $\ell\in D$ and $a\in\NN^m$,
\[
e_\ell(a)=\sum_{i=1}^mv_\ell(q_i)\,a_i,
\]
so that $\ell^{e_\ell(a)}$ is the exact power of $\ell$ dividing $q^a$. Truncate the logarithm: put
\begin{gather*}
T_i=\Bigl\lceil\frac{Fw_i}{v_0}\Bigr\rceil,\qquad G_i(t)=\sum_{1\le k<T_i}\frac{(-1)^{k-1}}kt^k,\\
L_i=\operatorname{lcm}(1,\dots,T_i-1),\qquad D_H=\prod_{i=1}^mL_i^{\lfloor H/w_i\rfloor}.
\end{gather*}

\begin{lemma}[{\cite[Lemma~2.2]{Kri}}]\label{lem:trunc}
Let $H=NR$ with $N\ge N_0$, where $R$ and $N_0$ are as in Theorem~\ref{thm:interp} for $y_j=r^j$ and
$\zeta_{ji}=jp_i/q_i$. Then the map
$P\mapsto\bigl(P(r^j(1+t),\,jp_1/q_1+G_1(t)+u_1,\dots,jp_m/q_m+G_m(t)+u_m)\bigr)_{j<K}$
from $\cP_W(H)$ to $\bigoplus_{j<K}\cJ_V(H)$ is surjective.
\end{lemma}

The proof in \cite{Kri} uses only that the $y_j=r^j$ are distinct and nonzero, that $F>2/\theta$, and that $G_i-\log(1+t)$ is divisible by
$t^{T_i}$, so it applies to arbitrary denominators $q_i$. We call these values of $H$ \emph{admissible}.

\subsection{The matrix}
The columns are indexed by $\sigma=(h,\alpha)$ with $w_0h+w\cdot\alpha\le H$, the rows by $\rho=(j,s,\beta)$ with
$0\le j<K$ and $v_0s+(w\cdot\beta)/\theta<H$, and the entries are
\begin{equation}\label{eq:entry}
\cM_H(\rho,\sigma)=[t^su^\beta]\ r^{jh}(1+t)^h\prod_{i=1}^m\Bigl(j\frac{p_i}{q_i}+G_i(t)+u_i\Bigr)^{\alpha_i}.
\end{equation}
Let $M$ be the number of rows. By Lemma~\ref{lem:trunc}, for admissible $H$ the matrix has rank $M$; we fix $M$ columns on
which the minor is nonzero, write $\cM_H$ for this $M\times M$ submatrix and put $\Delta_H=\det\cM_H\ne0$. Let
\[
\wbar=\frac1{MH}\sum_\rho w\cdot\beta_\rho,\qquad N_A(H)=\#\{a\in\NN^m:\ w\cdot a\le AH\}\quad(0<A<1).
\]

\begin{lemma}[{\cite[Lemma~2.2]{Yu}}]\label{lem:count}
As $H\to\infty$ with all other data fixed,
\[
M\sim\frac{K\theta^mH^{m+1}}{(m+1)!\,v_0\prod_iw_i},\qquad N_A(H)\sim\frac{(AH)^m}{m!\prod_iw_i},
\]
and $0\le\wbar\le\theta$ for every $H$.
\end{lemma}

The row and column sets depend on the $q_i$ only through the weights $w_i$, and Lemma~\ref{lem:count} holds for
arbitrary positive weights (Riemann sums for two simplices).
\section{The arithmetic lower bound}\label{sec:arith}

\subsection{Clearing denominators}
Multiply column $\sigma=(h,\alpha)$ of $\cM_H$ by $r_2^{(K-1)h}q^\alpha$ and row $\rho=(j,s,\beta)$ by $D_Hq^{-\beta}$, and
call the result $\widetilde\cM_H$. As in \cite[(3.1)]{Kri} and \cite[Lemma~7 and (19)]{LJZ},
\begin{equation}\label{eq:cleared}
\widetilde\cM_H(\rho,\sigma)=D_H\,r_1^{jh}r_2^{(K-1-j)h}\binom\alpha\beta\,[t^s]\,(1+t)^h\prod_{i=1}^m
\bigl(jp_i+q_iG_i(t)\bigr)^{\alpha_i-\beta_i},
\end{equation}
with the convention that the entry is $0$ if $\beta\not\le\alpha$. Indeed, $[u^\beta]$ of \eqref{eq:entry} is
$\binom\alpha\beta\prod_i(jp_i/q_i+G_i)^{\alpha_i-\beta_i}$ times $r^{jh}(1+t)^h$; the factor $q^{\alpha-\beta}$ clears the
$q_i$, and $r_2^{(K-1)h}r^{jh}=r_1^{jh}r_2^{(K-1-j)h}$. This is the matrix of \cite[(3.1)]{YuR} with the twist
$r_1^{jh}r_2^{(K-1-j)h}$ in front and without the factor $2\mathrm i$ on $p_i$.

\subsection{One row decomposition for each prime}
Put $\cA_H=\{a\in\NN^m:w\cdot a\le H\}$ and let $\mathcal L_H=\{0,\dots,K-1\}\times\cA_H\times\{0,\dots,\lfloor H/w_0\rfloor\}$
be the set of labels. For a label $\lambda=(j',a,k)$ define a vector indexed by the selected columns,
\[
v_\lambda(h,\alpha)=\begin{cases}r_1^{j'h}\,r_2^{(K-1-j')h}\binom hk\binom\alpha a\prod_{i=1}^m(j'p_i)^{\alpha_i-a_i}
&\text{if }a\le\alpha\text{ and }k\le h,\\0&\text{otherwise.}\end{cases}
\]
These are the vectors of \cite[\S3]{Kri}. They have integer entries and depend neither on a row nor on a prime.

\begin{lemma}\label{lem:rowdec}
Let $\ell\in D$. For a row $\rho=(j,s,\beta)$ and a label $\lambda=(j',a,k)$ put
\[
c^{(\ell)}_{\rho,\lambda}=D_H\binom a\beta\,\frac{q^{a-\beta}}{\ell^{e_\ell(a)-e_\ell(\beta)}}\,
[t^{s-k}]\prod_{i=1}^mG_i(t)^{a_i-\beta_i}
\]
if $j'=j$, $a\ge\beta$ and $k\le s$, and $c^{(\ell)}_{\rho,\lambda}=0$ otherwise.
Then $c^{(\ell)}_{\rho,\lambda}\in\ZZ$, and
\begin{equation}\label{eq:rowdec}
\widetilde\cM_H(\rho,\cdot)=\sum_{\lambda=(j',a,k)\in\mathcal L_H}\ell^{\max\{0,\,e_\ell(a)-e_\ell(\beta)\}}\,c^{(\ell)}_{\rho,\lambda}\,
v_\lambda,
\end{equation}
where the maximum is only notational: whenever $c^{(\ell)}_{\rho,\lambda}\ne0$ we have $a\ge\beta$, so $e_\ell(a)-e_\ell(\beta)\ge0$.
\end{lemma}

\begin{proof}
Fix a selected column $\sigma=(h,\alpha)$ with $\beta\le\alpha$ (otherwise both sides vanish at $\sigma$). Expand each
factor of \eqref{eq:cleared} binomially, indexing the power of $q_iG_i$ by $a_i-\beta_i$ with $\beta_i\le a_i\le\alpha_i$;
write $(1+t)^h=\sum_k\binom hkt^k$; and use $\binom\alpha\beta\binom{\alpha-\beta}{a-\beta}=\binom\alpha a\binom a\beta$.
This gives
\[
\widetilde\cM_H(\rho,\sigma)=\sum_{\beta\le a\le\alpha}\ \sum_{k\le\min(s,h)}q^{a-\beta}
\Bigl[D_H\binom a\beta[t^{s-k}]\prod_iG_i^{a_i-\beta_i}\Bigr]\,v_{(j,a,k)}(\sigma).
\]
Now write $q^{a-\beta}=\ell^{e_\ell(a)-e_\ell(\beta)}\cdot q^{a-\beta}\ell^{-(e_\ell(a)-e_\ell(\beta))}$; the second factor is
an integer because $v_\ell(q^{a-\beta})=e_\ell(a)-e_\ell(\beta)$ for $a\ge\beta$. Since the column satisfies
$w_0h+w\cdot\alpha\le H$, the labels that occur lie in $\mathcal L_H$, and extending the sum to $\mathcal L_H$ adds only zero
terms. Finally $a_i-\beta_i\le\lfloor H/w_i\rfloor$ and $L_iG_i\in\ZZ[t]$, so $D_H[t^{s-k}]\prod_iG_i^{a_i-\beta_i}\in\ZZ$.
\end{proof}

This is the denominator decomposition of \cite[Lemma~3.2(b)]{YuR}, with the twist placed in the vectors. That is possible
because Yu's denominator labels already contain the index $j'$: the twist depends only on $j'$ and on the column. It
is also \cite[Lemma~3.1]{Kri}, with the power $b^{e(a)}$ of a single base replaced by the $\ell$-part of $q^a$.

\subsection{Divisibility and the lower bound}
We use Yu's divisibility lemma \cite[Lemma~3.1]{Yu} in the following form \cite[Lemma~3.2]{Kri}: \emph{let $b\in\mathsf R$ and let $U$ be an
$I\times I'$ matrix over a commutative ring $\mathsf R$, $|I|=|I'|$, whose rows are $U_i=\sum_{\lambda\in J}b^{e(i,\lambda)}c_{i,\lambda}v_\lambda$
with $e(i,\lambda)\in\NN$, $c_{i,\lambda}\in\mathsf R$, and $e(i,\lambda)=e_1(\lambda)-e_0(i)$ whenever $c_{i,\lambda}\ne0$, for some functions $e_0:I\to\NN$ and $e_1:J\to\NN$. If $e_1\ge A_0$ outside a set $J_{\mathrm{low}}\subseteq J$,
then $b^\kappa\mid\det U$ with $\kappa=\max\{0,(|I|-|J_{\mathrm{low}}|)A_0-\sum_ie_0(i)\}$.} (Expand $\det U$ by the Cauchy--Binet
formula for $U=CV$.) Put $\Lambda=4\log2$; recall $\log\operatorname{lcm}(1,\dots,N)\le\Lambda N$ \cite{Han72}.

\begin{proposition}\label{prop:arith}
Let $0<A<1$ and $0<\eta<1$. If
\begin{equation}\label{eq:labelcap}
K\bigl(1+\lfloor H/w_0\rfloor\bigr)N_A(H)\le\eta M,
\end{equation}
then
\begin{equation}\label{eq:arith}
\frac{\log|\Delta_H|}{MH}\ge-1+A(1-\eta)\tau_-+(1-\tau_+)\wbar-\Ear,
\end{equation}
where
\[
\Ear=\frac{\Lambda Fm}{v_0}+\frac{(K-1)\log r_2}{w_0}+\frac\theta{w_*}.
\]
\end{proposition}

\begin{proof}
\emph{One prime.} Fix $\ell\in D$ and put $A_\ell=\lceil l_\ell AH/\log\ell\rceil$. Let $\mathcal L_{\mathrm{low}}$ be the set
of labels with $w\cdot a\le AH$; then $|\mathcal L_{\mathrm{low}}|\le K(1+\lfloor H/w_0\rfloor)N_A(H)\le\eta M$. For a label
with $w\cdot a>AH$, the lower bound in \eqref{eq:box} gives
\[
e_\ell(a)\log\ell=\sum_ia_iv_\ell(q_i)\log\ell\ge l_\ell\sum_ia_iw_i=l_\ell\,w\cdot a,
\]
so $e_\ell(a)\ge A_\ell$ (if $l_\ell>0$ the inequality $w\cdot a>AH$ is strict, and $e_\ell(a)$ is an integer). By
Lemma~\ref{lem:rowdec} and Yu's lemma with $\mathsf R=\ZZ$, $e_0(\rho)=e_\ell(\beta_\rho)$ and $e_1(j',a,k)=e_\ell(a)$, the
power $\ell^{k_\ell}$ divides $\det\widetilde\cM_H$, where $k_\ell=\max\{0,(M-|\mathcal L_{\mathrm{low}}|)A_\ell-\sum_\rho
e_\ell(\beta_\rho)\}$.

\emph{All primes.} The powers $\ell^{k_\ell}$ for distinct $\ell$ are coprime and $\det\widetilde\cM_H$ is a nonzero integer, so
$\log|\det\widetilde\cM_H|\ge\sum_\ell k_\ell\log\ell$. Using $(M-|\mathcal L_{\mathrm{low}}|)A_\ell\log\ell\ge(1-\eta)Ml_\ell AH$
and, by the upper bound in \eqref{eq:box}, $\sum_\rho e_\ell(\beta_\rho)\log\ell\le u_\ell\sum_\rho w\cdot\beta_\rho=u_\ell MH\wbar$,
we obtain
\[
\log|\det\widetilde\cM_H|\ge MH\bigl(A(1-\eta)\tau_--\tau_+\wbar\bigr).
\]

\emph{Undoing the scaling.} By definition,
\begin{multline*}
\log|\det\widetilde\cM_H|=M\log D_H+\sum_\sigma\Bigl[(K-1)h_\sigma\log r_2+\sum_i\alpha_{\sigma,i}\log q_i\Bigr]\\
-\sum_\rho\sum_i\beta_{\rho,i}\log q_i+\log|\Delta_H|.
\end{multline*}
Each column has $\sum_i\alpha_i\log q_i\le w\cdot\alpha\le H$ and $h\le H/w_0$. For the rows, $\log q_i>w_i-1$ and
$\sum_i\beta_i\le w\cdot\beta/w_*$ give
\[
\sum_\rho\sum_i\beta_{\rho,i}\log q_i\ge MH(\wbar-\wbar/w_*)\ge MH(\wbar-\theta/w_*),
\]
by Lemma~\ref{lem:count}. Finally $\log D_H\le\sum_i(H/w_i)\Lambda(T_i-1)<H\Lambda Fm/v_0$. Combining these bounds gives
\eqref{eq:arith}.
\end{proof}

In contrast with \cite[Prop.~3.3]{Kri}, the row terms no longer cancel: the gain is $A(1-\eta)\tau_-$ and the row cost is
$\tau_+\wbar$. Compared with \cite[Prop.~3.3]{YuR}, the only new cost is the term $(K-1)\log r_2/w_0$ of \cite[(18)]{LJZ}.
\section{Proof of Theorem~\ref{thm:R}}\label{sec:proof}

\subsection{The analytic upper bound}
Put $c_0=(\log2)/4$ and $\rbar=1+\max(r_1,r_2)$.

\begin{proposition}[{\cite[Prop.~4.1]{Kri}}]\label{prop:analytic}
Let $0<A<1$ and $0<\eta<1$. For every admissible $H$,
\begin{equation}\label{eq:analytic}
\frac{\log|\Delta_H|}{MH}\le\Ean+\varrho_H+\max\Bigl\{-\frac{c_0\eta^2M}{HN_A(H)},\ -\nu\bigl(A(1-\eta)-\wbar\bigr)\Bigr\},
\end{equation}
where
\[
\Ean=\frac\nu F+\frac{2\log2}{v_0}+\frac{100K\rbar}{w_0}+\frac{\log4+\log K+\nu+\log(200K\rbar)}{w_*}
\]
and $\varrho_H\to0$ as $H\to\infty$, uniformly in the choice of columns.
\end{proposition}

The proof in \cite{Kri} (the bound of \cite[\S3]{OAI} and \cite[Prop.~2.3]{Yu} in the logarithmic setting of
\cite[\S5]{LJZ}) uses the pairs $(p_i,q_i)$ only through $|\xi-p_i/q_i|\le q_i^{-\nu}$ and $w_i<\log q_i+1$, and it uses only
$\nu>0$; here \eqref{eq:nu} holds with $\nu\ge1+\varepsilon/2$.

\subsection{Parameters}
We use the parameter lemma of \cite[Lemma~5.1]{Kri} (Yu's \cite[Lemma~4.1]{Yu}) at the exponent $s_0-1=1+\varepsilon/2>1$:
there are rationals $\theta,A,B,C,\eta$ with $\theta,A,B,\eta\in(0,1)$ and $C>1$ such that
\begin{equation}\label{eq:wedge}
A^2<\theta<A<B<\min\Bigl\{\frac1C,\ C\theta\Bigr\},\qquad C>\frac A\theta,\qquad C\theta<1,
\end{equation}
and, writing $a_\eta=A(1-\eta)$,
\begin{equation}\label{eq:gap}
g:=(s_0-1)(a_\eta-\theta)-(1-a_\eta)=s_0a_\eta-(s_0-1)\theta-1>0.
\end{equation}
In particular $\theta<a_\eta$. The conditions \eqref{eq:wedge} imply $CA<1$, $CB<1$, $B>A$ and $C\theta>B$; the condition $C>A/\theta$
is what makes the interval for $B$ nonempty. These parameters depend only on $\varepsilon$.

\subsection{The contradiction}
Choose the remaining data in the following order.
\begin{enumerate}
\item As $\delta\downarrow0$ we have $\nu+\tau_-\to s_0$ and $\nu+\tau_+-1\to s_0-1$. Fix $\delta>0$ with $2|D|\delta\le1$, so that
$\tau_+-\tau_-\le1$, and
\begin{equation}\label{eq:G}
g_\delta:=(\nu+\tau_-)\,a_\eta-(\nu+\tau_+-1)\,\theta-1>0.
\end{equation}
Note $\nu+\tau_+-1\ge s_0-1>0$. Put $\kappa_0=\min\{g_\delta,1/2\}$.
\item Choose a rational $F>2/\theta$ with $\nu/F<\kappa_0/4$.
\item For an integer $m$ put $K=\lfloor C^m\rfloor$, $w_0=B^{-m}$ and $v_0=2K\theta^mw_0$. Then $Kw_0\theta^m/v_0=1/2$, so
\eqref{eq:interp-hyp} holds when $K\ge1$. As in \cite[\S5]{Kri}, as $m\to\infty$ we have $K/w_0\le(CB)^m\to0$, $v_0\to\infty$
exponentially, $2(m+1)KA^m\to0$ and $\Gamma:=\eta^2(B/A)^m/(2(m+1))\to\infty$. Fix $m$ with $K\ge1$, $c_0\Gamma>2$,
$2(m+1)KA^m<\eta/2$ and
\[
\frac{\Lambda Fm+2\log2}{v_0}+\frac{100K\rbar+(K-1)\log r_2}{w_0}<\frac{\kappa_0}4.
\]
\item Choose the pairs $(p_i,q_i)$ as in Section~\ref{sec:setup}, with $w_*$ so large that the terms of $\Ean+\Ear$ with
denominator $w_*$ sum to less than $\kappa_0/4$.
\item Let $H\to\infty$ through admissible values.
\end{enumerate}
By Lemma~\ref{lem:count} and $v_0=2K\theta^mw_0$, at fixed data
\[
\frac{\eta^2M}{HN_A(H)}\to\Gamma,\qquad\frac{K(1+\lfloor H/w_0\rfloor)N_A(H)}M\to2(m+1)KA^m<\frac\eta2;
\]
these limits do not depend on the weights $w_i$, since $\prod_iw_i$ cancels. So for large admissible $H$ the label cap
\eqref{eq:labelcap} holds, $c_0\eta^2M/(HN_A(H))>3/2$ and $|\varrho_H|<\kappa_0/4$; and $E:=\Ean+\Ear<3\kappa_0/4$.

Put $\Phi_0=-1+a_\eta\tau_-+(1-\tau_+)\wbar$, the main term of \eqref{eq:arith}. Since $0\le\wbar\le\theta<a_\eta$ and $\tau_+-\tau_-\le1$,
\[
a_\eta\tau_-+(1-\tau_+)\wbar=\tau_-(a_\eta-\wbar)+(1+\tau_--\tau_+)\wbar\ge0,\qquad\text{so }\Phi_0\ge-1.
\]
Since $\nu+\tau_+-1>0$ and $\wbar\le\theta$,
\[
\Phi_0+\nu(a_\eta-\wbar)=(\nu+\tau_-)a_\eta-(\nu+\tau_+-1)\wbar-1\ge g_\delta.
\]
Hence $\Phi_0-\max\{-c_0\eta^2M/(HN_A(H)),\,-\nu(a_\eta-\wbar)\}\ge\min\{1/2,g_\delta\}=\kappa_0>E+|\varrho_H|$, which contradicts
Propositions~\ref{prop:arith} and~\ref{prop:analytic}. So \eqref{eq:R} holds for $x=\log r$.

\subsection{General \texorpdfstring{$x$}{x}}
Let $x=u\log s+v$ with $u=u_1/u_2$ and $v=v_1/v_2$ in lowest terms, $u_2,v_2>0$. Given $p/q$, put $P'=u_2(v_2p-v_1q)$ and
$Q'=|u_1|v_2q$, changing the sign of $P'$ if $u_1<0$. Then $P'/Q'=(p/q-v)/u$, so $|\log s-P'/Q'|=|x-p/q|/|u|$. Also
$q\mid Q'$ gives $s_D(Q')\ge s_D(q)$, and $Q'\le|u_1|v_2q$. If $|x-p/q|\le s_D(q)q^{-2-\varepsilon}$, then
\[
\Bigl|\log s-\frac{P'}{Q'}\Bigr|\le\frac{(|u_1|v_2)^{2+\varepsilon}}{|u|}\,\frac{s_D(Q')}{Q'^{2+\varepsilon}}\le\frac{s_D(Q')}{Q'^{2+\varepsilon/2}}
\]
for large $q$, which contradicts the case $x=\log s$ with $\varepsilon/2$. This proves Theorem~\ref{thm:R}.
\qed
\section{Proof of the corollaries}\label{sec:cor}

\begin{proof}[Proof of Corollary~\ref{cor:conv}]
Let $\varepsilon>0$. By Theorem~\ref{thm:R}, $q_k^{-2}\ge|x-p_k/q_k|>s_D(q_k)q_k^{-2-\varepsilon}$ for large $k$, so
$1\le s_D(q_k)<q_k^\varepsilon$. Continued-fraction convergents satisfy $|x-p_k/q_k|<q_k^{-2}$ and $q_k\to\infty$ because $x$
is irrational (Theorem~\ref{thm:R} with $D=\varnothing$ and $q$ a multiple of a putative denominator of $x$).
\end{proof}

If instead $|x-p_k/q_k|\le q_k^{-1-\delta}$ for some $\delta\in(0,1]$, the same argument gives
$\limsup_k\log s_D(q_k)/\log q_k\le1-\delta$. This contains \cite[Cor.~1.3]{Kri}: taking for $D$ the set of primes up to $X$
shows that $q_k$ has a prime factor larger than $X$ for all large $k$, that is, the greatest prime factor $P(q_k)$ tends to
infinity.

\begin{proof}[Proof of Corollary~\ref{cor:digits}]
(a) If $b^k\mid q$ and $D$ is the set of primes dividing $b$, then $v_\ell(q)\ge kv_\ell(b)$ for $\ell\in D$, so
$s_D(q)\ge b^k$; apply Theorem~\ref{thm:R}.

(b)--(d) Yu deduces the corresponding statements for $\pi$ \cite[Thms.~1.3, 1.4 and Cor.~1.5]{YuR} from the inequality
(a) for $\pi$ \cite[(5.1)]{YuR}, and his arguments use only two properties of the number: the inequality (a), and
irrationality (so that no two fixed starting positions match forever). Both hold for $x$. In outline:
\begin{itemize}
\item \emph{Separation.} If $d[i,i+L)=d[i+n,i+n+L)$ with $n\ge1$, then $q=b^i(b^n-1)$ and
$p=\lfloor b^{i+n}x\rfloor-\lfloor b^ix\rfloor$ satisfy $|qx-p|\le b^{-L}$, and (a) with $b^i\mid q$ gives $L\le n+\eta(i+n)$
once $i+n$ is large \cite[Lemma~5.1]{YuR}.
\item \emph{First repeat.} If $r_b(k)\le\lambda k$ for all large $k$ with some $\lambda<2$, then at every large increase of
$r_b$ the earlier matching position strictly decreases, by separation and a case analysis of overlapping matches; this is
an infinite descent in $\NN$ \cite[\S5.3]{YuR}. Since the length-$k$ factors starting before $r_b(k)$ are distinct,
$p_b(k)\ge r_b(k)$.
\item \emph{Fifteen blocks.} Every binary word of length $15$ satisfies one of six shift relations
$e_{c+j+g}+e_{c+j+h_1}=e_{c+j+h_2}+e_{c+j}$ ($0\le j\le g$), at some offset $c$ with $c+2g<15$, $(h_1,h_2)\in\{(1,0),(2,0),(3,0),(1,2),(1,4),(6,0)\}$, $g=h_1+h_2$; this is a
finite check. If fifteen blocks took at most two values, such a relation would give $q=b^{i+ct}P(b^t)$ with
$P(T)=(T^{h_1}-1)(T^{h_2}+1)$ and $|qx-p|\le4b^{-t(g+1)}$, contradicting (a) for large $t$ \cite[\S5.4]{YuR}.
\item \emph{Hamming distance.} Part (d) follows from (c) by counting disjoint groups of fifteen aligned blocks in $[N,2N)$
\cite[proof of Cor.~1.5]{YuR}.
\end{itemize}
We checked these arguments, and re-ran the finite enumeration for the fifteen-block lemma with the script
\texttt{fifteen\_blocks.py} in \texttt{code/}. The numbers of surviving words of lengths $0,1,\dots,15$ are
\[
1,2,4,6,10,14,20,20,22,24,30,24,24,16,8,0.
\]

(e) The hypothesis of \cite[Thm.~1.1 and Thm.~1.3(3)]{Yu03} is exactly the inequality (a) for an irrational number
\cite[(1.2)]{Yu03}. Yu shows that it makes the digit sequence \emph{separated} in a signed sense \cite[Lemma~2.1]{Yu03}, and
that every aperiodic separated word has $\liminf_kp(k)/k\ge3$ \cite[Thm.~1.1]{Yu03}.
\end{proof}

The threshold $3$ in (e) is attained by the Thue--Morse word, which is separated \cite[Thm.~1.2]{Yu03}; so (e) is the
limit of what separation alone can give.
\section{The numerator half}\label{sec:numerator}

The full Ridout inequality for $x$ would be $|x-p/q|>s_P(|p|)\,s_D(q)\,q^{-2-\varepsilon}$. For $\pi$, Yu proves the
numerator part with a second decomposition of the same cleared matrix \cite[Lemma~3.2(a)]{YuR}. There the entries are
$D_H[t^su^\beta](1+t)^h\prod_i(2\mathrm ijp_i+q_iG_i+u_i)^{\alpha_i}$, and treating $2\mathrm ijp_i$ as the perturbation
expands every row in the vectors $D_H[t^su^a](1+t)^h\prod_i(q_iG_i+u_i)^{\alpha_i}$, with coefficients divisible by
$p^{a-\beta}$. These vectors do not depend on the interpolation index $j$, so the $K$ row blocks share one set of labels
$(s,a)$, and the number of low labels is a factor $K$ smaller than if each row block had its own copy $(j,s,a)$ of the
labels. This is the effect of
$e^{2\pi\mathrm ij}=1$: all centres have the same multiplicative coordinate $1+t$.

For $\log r$ the cleared entries \eqref{eq:cleared} carry the factor $r_1^{jh}r_2^{(K-1-j)h}$, which depends on the row
block $j$ and on the column at the same time. If it is put into the vectors, they depend on $j$; the labels become
$(j,s,a)$, each row block has its own copy of the label set, and the identity assignment $a=\beta$ shows that the
divisibility lemma gives nothing. The factor cannot go into the coefficients, which depend only on the row and the label;
and expanding it in the $Y$-degree around a common centre adds a label coordinate with $H/w_0$ values, which makes the
number of low labels exceed $M$ as $H\to\infty$. The following statement shows that this is not a matter of bookkeeping.

In this section we call $H=NR$ \emph{admissible} if $N$ is at least the threshold $N_0$ of Theorem~\ref{thm:interp} for each of
the $2^m$ families of centres $y_j=r^j$, $\zeta_{ji}\in\{0,\,jp_i/q_i\}$ (one choice for each $i$); this is a finite maximum, and
$R$ does not depend on the centres.

\begin{proposition}\label{prop:p0}
Let $E(P)$ be the cleared matrix \eqref{eq:cleared}, on all columns, with every $p_i$ replaced by $Pp_i$. For admissible $H$
\textup{(}in the sense of this section\textup{)} the matrix $E(0)$ has full row rank $M$.
\end{proposition}

\begin{proof}
$E(0)$ is obtained by rescaling rows and columns from the matrix of Lemma~\ref{lem:trunc} with centres $y_j=r^j$ and
$\zeta_{ji}=0$. Theorem~\ref{thm:interp} allows arbitrary $\zeta_{ji}$, not necessarily distinct, and its weight thresholds do not
depend on the centres; the proof of Lemma~\ref{lem:trunc} is unchanged.
\end{proof}

The same holds if only some of the $p_i$ are replaced by $0$. For $\pi$, by contrast, the matrix at $p=0$ consists of $K$
identical row blocks, so its rank is at most $M/K$.

\begin{proposition}\label{prop:formal}
Let $\ell$ be a prime, write $p_i=\ell^{n_i}p_i'$, and let $E(X)$ be the cleared matrix \eqref{eq:cleared}, on all columns,
with $\ell^{n_i}$ replaced by $X^{n_i}$ for an indeterminate $X$. Suppose that the rows of $E(X)$ have a decomposition of Yu's type, that is, valid on all columns:
$E(X)_\rho=\sum_\lambda X^{e_1(\lambda)-e_0(\rho)}c_{\rho,\lambda}v_\lambda$ with $c_{\rho,\lambda}\in\ZZ[X]$ and vectors
$v_\lambda$ over $\ZZ[X]$ satisfying the hypotheses of Yu's lemma with some threshold $A_0$ and low set $J_{\mathrm{low}}$. Then,
for admissible $H$, $(M-|J_{\mathrm{low}}|)A_0\le\sum_\rho e_0(\rho)$; that is, the lemma gives $\kappa=0$.
\end{proposition}

\begin{proof}
Yu's lemma over $\ZZ[X]$ gives $X^\kappa\mid\det E(X)_S$ for every set $S$ of $M$ columns. If $\kappa>0$, every maximal minor of
$E(0)$ vanishes. But $E(0)$ is the matrix of Proposition~\ref{prop:p0} with $\zeta_{ji}=0$ for $n_i>0$ and $\zeta_{ji}=jp_i/q_i$ for
$n_i=0$, which has full row rank.
\end{proof}

Yu's numerator decomposition is of this type: its vectors do not involve $p$, and the power of $\ell$ comes only from
$p^{a-\beta}=X^{e(a)-e(\beta)}p'^{a-\beta}$. So for $\log r$ no decomposition of Yu's type, with the twist placed anywhere,
gives any numerator gain, at any sufficiently large admissible $H$. Proposition~\ref{prop:formal} does not exclude arguments that
use a special subspace of polynomials on which $E(0)$ is singular to high order, or congruences of $r$ and $q_i$ rather
than of $p$. We do not see such an argument.

Finally, since $|1/\xi-q/p|\asymp|\xi-p/q|$ for $p/q$ near $\xi$, the numerator half of Ridout's theorem for $\log r$ is
equivalent to the denominator half for $1/\log r$. The natural interpolation curve for $1/\log r$ has a pole at the
origin, and its local expansions involve powers of $1/\xi$, which would have to be approximated as well. We leave this case
open.

\begin{remark}\label{rem:walls}
Two further facts close the numerator form for this machine, in the following sense. Call Proposition~\ref{prop:formal}
\emph{wall~F}.
\begin{itemize}
\item \emph{Wall~S (separated weights).} Without any row decomposition, a numerator valuation can be extracted from
Cauchy--Binet bounds only when the number of $t$-jets is at most comparable to the $X$-degrees ($v_0\gtrsim w_i$), or when the
$Y$-degree is smaller than the $X$-degrees. Both are excluded by the hypotheses of Theorem~\ref{thm:interp}: its proof
\cite[\S2.2, (2.9)]{OAI} requires successively separated weights, in particular $w_i>C\,v_0$ with a constant $C$ that grows faster
than exponentially in $m$, while \eqref{eq:interp-hyp} bounds $w_0/v_0$ by $1/(K\theta^m)$.
\item \emph{Wall~P (product formula).} One can make the multiplicative centres $\ell$-adically close by replacing $r$ by
$r^{d}$ with $d=o_\ell\ell^N$, where $o_\ell$ is the order of $r$ modulo $\ell$. The $\ell$-adic valuation gained in this way is
paid for, at least at par, by the archimedean cost of the larger centres (the twist and the radius in
Proposition~\ref{prop:analytic}).
\end{itemize}
These statements were obtained in a separate study of possible escapes. Walls~S and~P are recorded here as heuristic
explanations, not as theorems. A proof of the numerator form would need either a zero estimate without separated weights or a
different auxiliary construction.
\end{remark}

\smallskip\noindent\textbf{Open problem.} Let $x=u\log s+v$ be as in Theorem~\ref{thm:R} and let $P\ne\varnothing$ be a finite set of
primes. Is it true that $|x-p/q|>s_P(|p|)\,s_D(q)\,q^{-2-\varepsilon}$ for all large $q$ and all $p\ne0$? Yu's argument for $\pi$
does not transfer: the independence of his numerator vectors from the interpolation index $j$ comes from $e^{2\pi\mathrm ij}=1$,
whereas for $\log r$ the multiplicative centres $r^j$ move with $j$ and the cleared matrix keeps full rank at $p=0$
(Proposition~\ref{prop:p0}).
\section{Exact checks}\label{sec:remarks}

Two algebraic steps were checked in exact arithmetic. The scripts are in the ancillary folder \texttt{code/}. These checks
test identities used in the proof; the proof does not depend on them.
\begin{itemize}
\item \texttt{row\_decomp\_check.py} (seed $1$; python-flint) builds matrices of the form \eqref{eq:cleared} directly from
the definition \eqref{eq:entry} for $9$ small configurations. They have $r\in\{3/2,2/3,5/7,2,4/9,1/2,10\}$, denominators that are not
powers of one integer (for example $(q_1,q_2)=(12,18)$, $(20,45)$, $(50,35)$), sets $D$ of two or three primes, $m\in\{1,2\}$
and truncation orders $T_i\le5$. For simplicity the row, column and label sets are boxes in the indices. The script
verifies \eqref{eq:cleared} and, for every $\ell\in D$, the decomposition \eqref{eq:rowdec} entry by entry, together with the
integrality of every $c^{(\ell)}_{\rho,\lambda}$. It then checks the divisibility $\ell^\kappa\mid\det$ of Yu's lemma for every
$\ell\in D$ and every threshold $A_0$, on $300$ random nonsingular square submatrices per configuration. All checks pass. In $4$
configurations there are triples (submatrix, $A_0$, $\ell$) with $\kappa>0$, $860$ in total; for $\ell=7$ in the configuration
$r=5/7$, $(q_1,q_2)=(14,28)$ the $\ell$-adic valuation of the determinant equals $\kappa$ in some cases.
\item \texttt{numerator\_obstruction.py} illustrates Section~\ref{sec:numerator}. It builds the matrix $E(P)$ on small boxes for
a model with all multiplicative centres equal to $1$ (as for $\pi$) and for the log model with centres $r^j$, and estimates
the order $\operatorname{ord}_P\det E(P)_S$ of maximal minors by $(v_\ell(\det E(\ell^{40})_S)-v_\ell(\det E(\ell^{20})_S))/20$. On the six boxes with
more columns than rows (``wide''), in the first model the rank of $E(0)$ is at most the size of one row block, and the order is
between $2$ and $20$ on every nonsingular maximal minor tested. In the log model $E(0)$ has full row rank in four of the six
wide boxes, and in each of these four, for columns chosen by pivoting on $E(0)$, the order is $0$ while $\det E(1)_S\ne0$. (On random columns of these very small boxes the order is
often positive in the log model too, because truncation makes $E(0)$ sparse; the boxes illustrate the mechanism, not the
asymptotic regime.)
\item \texttt{params\_exact.py} verifies the inequalities \eqref{eq:wedge} and \eqref{eq:gap} in exact rational arithmetic for the
explicit choices of the proof of \cite[Lemma~5.1]{Kri}, at $s_0-1\in\{1.001,1.01,1.1,1.5,2,5\}$.
\end{itemize}

We also compared the numbers $\log2$, $\log3$, $\log(3/2)$, $\log(5/7)$, $\log10$ and $2\log3-\log5+1/3$ with the controls
$\sqrt2$ (for which Ridout's theorem holds) and $\pi$. For $D=\{2,3,5\}$, every $D$-smooth $d\le10^{15}$ and every
continued-fraction convergent $n/m$ of $dx$ with $m\le10^6$, we computed the excess
$\varepsilon(q)=\log(s_D(q)/(q\|qx\|))/\log q$ for $q=dm$. Its maximum over $q\in[10^k,10^{k+1})$ tends to decrease, from
$0.55$--$1.31$ at $k=3$ to $0.16$--$0.24$ at $k=20$, for all eight numbers, controls included. These floating-point computations are evidence of
consistency only and are not used anywhere.
\section{Formal verification}\label{sec:lean}

Theorem~\ref{thm:R}, its extension to $\sum_kc_k\log s_k+v$, Corollary~\ref{cor:conv} for the continued-fraction convergents,
and Corollary~\ref{cor:digits}(a)--(d) have been formalised in Lean~4 with Mathlib. The code is available at \leanurl{}
(commit \leancommit). The statements are written with Mathlib's definitions (\texttt{Real.log}, \texttt{Real.convergent},
\texttt{Nat.factorization}, floors and real powers) and a few short local definitions: the $D$-part
$\prod_{\ell\in D}\ell^{v_\ell(q)}$, the digit $d_n=\lfloor xb^{n+1}\rfloor\bmod b$, the first repeated factor (as an infimum),
the subword complexity (as the cardinality of the set of factors), the block values, the class $\mathcal V$ and the Hamming
count. For example, Theorem~\ref{thm:R} is
\begin{center}
\small
\begin{tabular}{l}
\texttt{theorem RidoutLog.theoremR :~StatementR}, \quad where \texttt{StatementR} says:\\
for all \texttt{s u v :~}$\QQ$ with \texttt{0 < s}, \texttt{s }$\ne$\texttt{ 1}, \texttt{u }$\ne$\texttt{ 0},\\
every \texttt{D :~Finset }$\NN$ and every $\varepsilon$\texttt{ > 0},\\
there is \texttt{Q} such that for all \texttt{q }$\ge$\texttt{ Q} and all \texttt{p :~}$\ZZ$\\
\quad\texttt{primePart D q * q\char`\^(-(2+}$\varepsilon$\texttt{)) < |(u * Real.log s + v) - p/q|}.
\end{tabular}
\end{center}
All final theorems depend only on the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, and there is
no \texttt{sorry} in the development or in the code it imports.

The formalisation is a Lean project built on our formalisation of \cite{Kri}, which is itself built, unmodified, on the Lean
library \cite{RLog} for $\mu(\log r)=2$ and the OpenAI library \cite{OAI} underneath. From these we use the moving-centre
interpolation theorem (Theorem~\ref{thm:interp}), the analytic upper bound, the parameter construction, the lemmas for clearing
denominators, the $r$-twisted row decomposition and Yu's divisibility lemma. Our new code, about $2300$ lines, is adapted from
Yu's Lean code for Ridout's theorem for $\pi$ \cite{YuR} (Apache License~2.0), ported from Lean~\texttt{v4.36.0}: the
multi-prime cofactor splitting and the arithmetic bound (about $460$ lines), the valuation profile and the parameter and
contradiction argument (about $600$ lines), and the corollaries, including Yu's kernel-checked finite enumeration for the
fifteen blocks (about $1200$ lines). What we changed is the matrix (the log matrix of \cite{RLog} with the twist of
Section~\ref{sec:arith} in place of the $\pi$ matrix of \cite{OAI}), the interface to the interpolation theorem and the analytic
bound of \cite{RLog}, the transfer from $\log s$ to $u\log s+v$, and the bridge from Yu's digit definitions to ours.

\begin{center}
\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.65\textwidth}}
\toprule
Here & Lean (namespace \texttt{RidoutLog})\\
\midrule
Theorem~\ref{thm:interp} & \lean{OAI.PiExponent.DistinctMultiplicative.separated_distinct_multiplicative_interpolation} \cite{RLog}\\
Lemma~\ref{lem:rowdec} & \lean{Arith.split_cofactor}, \lean{Arith.factor_det_exists}, \lean{Arith.prime_set_det_exists}\\
Proposition~\ref{prop:arith} & \lean{Arith.arith}\\
Proposition~\ref{prop:analytic} & \lean{RationalLogReview.Analytic.actual_minor_analytic_bound} \cite{RLog}\\
Section~\ref{sec:setup} (profiles) & \lean{Param.counterexample_profile}\\
Section~\ref{sec:proof} & \lean{Param.primePart_bound_of_arith}, \lean{log_primePart_bound}\\
Theorem~\ref{thm:R} & \lean{theoremR}, \lean{theoremR_linear}\\
Corollary~\ref{cor:conv} & \lean{corollaryR1}\\
Corollary~\ref{cor:digits}(a) & \lean{corollaryR2}\\
Corollary~\ref{cor:digits}(b) & \lean{corollaryR3_repeat}, \lean{corollaryR3_complexity}\\
Corollary~\ref{cor:digits}(c), (d) & \lean{corollaryR4}, \lean{corollaryR5}\\
\bottomrule
\end{tabular}
\end{center}

The formal statements are weaker than those of Section~\ref{sec:intro} in two respects. Corollary~\ref{cor:conv} is formalised
only for the continued-fraction convergents, not for arbitrary fractions with $|x-p_k/q_k|\le q_k^{-2}$. In
Corollary~\ref{cor:digits}(b) the two bounds $\limsup_kr_b(k)/k\ge2$ and $\limsup_kp_b(k)/k\ge2$ are formalised, but not the
middle inequality $\limsup_kp_b(k)/k\ge\limsup_kr_b(k)/k$ (which follows from $p_b(k)\ge r_b(k)$). Otherwise the formal
proof differs from the text in the following points, none of which weakens a statement.
\begin{itemize}
\item \emph{Parameters.} Instead of the parameter lemma at the exponent $s_0-1$ and the choices of Section~\ref{sec:proof}, the
formal proof takes the parameters of \cite{RLog} at the exponent $s_0$; their gap $s_0(a_\eta-\theta)-(1-\theta)$ is the gap
$g_\delta$ of \eqref{eq:G} at $\delta=0$, and the box radius $\delta$ is chosen afterwards. The collision branch uses the bound
$a_\eta\tau_-+(1-\tau_+)\wbar\ge-1/4$ for $\tau_+\le5/4$ (Yu's row floor) instead of $\tau_+-\tau_-\le1$.
\item \emph{Denominators and constants.} The clearing factor is that of \cite{RLog}, with $\operatorname{lcm}(1,\dots,T_i)$ in place
of $L_i$; this adds $\Lambda\sum_i1/w_i$ to $\Ear$. The analytic constants are those of \cite{RLog}. Only their limits matter.
\item \emph{Form of Theorem~\ref{thm:R}.} For $\log r$ it is first proved in Yu's eventual form, then transferred; in the formal
statement $D$ is any finite set of natural numbers (non-primes contribute the factor $1$).
\item \emph{Corollary~\ref{cor:digits}.} Part (b) is stated in the form ``for every $\delta>0$ there are arbitrarily large $k$
with $r_b(k)>(2-\delta)k$'', and likewise for $p_b(k)$. In part (d) the formal class allows sequences with arbitrary values in
$\NN$, which makes the statement stronger. In part (c) the blocks are compared through their integer values in base $b^t$.
\end{itemize}
The following are not formalised: Corollary~\ref{cor:digits}(e) (Yu's theorem \cite{Yu03} is formalised by its author under the
hypothesis of part (a), but we have not connected the two developments); the remark after Corollary~\ref{cor:conv}; the
statements of Section~\ref{sec:numerator}; and the exact checks of Section~\ref{sec:remarks}.

Lean and Mathlib are at Lean version \texttt{v4.34.1} and Mathlib commit \texttt{d13f23b}. The formal proof has not been replayed
in an independent kernel.

\subsection*{Acknowledgements}
The proof, the computations, the formalisation and the text were produced with the help of Claude (Anthropic), an AI
system. Independent AI review passes checked the argument and the text, and an independent AI check compared the
formal statements with this paper. Any errors are the author's responsibility.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}